\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Critical Rates for One Binary Product}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Irrational Critical Growth Rates for One Binary Product},
  pdfsubject={Finite bases and critical growth of generation length},
  pdfkeywords={Algebra length, multilinear identities, finite basis, critical growth}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\mbox{\nolinkurl{#1}}}}
\begin{document}
\title{\textbf{Irrational Critical Growth Rates\\[3pt] for One Binary Product}}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle

\begin{abstract}
Let $S$ generate a finite-dimensional algebra $A$ with one bilinear
multiplication. Its length relative to $S$ is the least $d$ for which
products of at most $d$ inputs from $S$ span $A$. For every positive
integer $a$ we give a finite-basis construction, uniform over fields,
for which the maximum length at $\dim A-\dim S\le B$ is
$2^{\rho_a B+O_a(1)}$, where $\rho_a=(a+\log_2 3)/(a+2)$.
The same estimate holds for every prescribed positive dimension of $S$.
Imposing a multilinear law of degree $d$ that fails in the class
lowers the rate by at least $\log_2(30/29)/(24(a+1)d)$.
The construction uses a periodic sequence of squares and one ordered
product. Commutators separate the output types, and paths of binary
forests yield a finite basis. An exact sequence over the integers gives
a common basis of identities over all fields for each $a$. It also
determines in every degree the change in multilinear codimension
when the distinct operations of the table are merged.
\end{abstract}


\section{One multiplication and a sequence of critical rates}\label{sec:intro}

Consider the periodic nonassociative multiplication given by
\begin{equation}\label{eq:basic}
 u_i u_i=v_i,\qquad v_i u_i=w_i,\qquad w_i w_i=u_{i+1}.
\end{equation}
All unlisted products vanish, including $u_iv_i$. On the interval from $u_0$ to $u_1$ a
generator $u_0$ reaches successive basis vectors in lengths $1,2,3,6$.
In the interval from $u_0$ through $u_m$ it takes $6^m$ leaves to reach $u_m$. Thus a single
operation can multiply length by six at a cost of three dimensions.

Consider now \emph{all} algebras satisfying the multilinear identities
common to the finite intervals of this table. An algebra in this class
comes with no distinguished basis. Does the maximum length over this
class grow faster than the windows suggest? Does the class retain
its rate when a multilinear identity that fails on a window is imposed?
Both answers are negative. Moreover, finitely many of the common
identities suffice to define the class.

\subsection{The invariant and the main result}

Fix a field $K$. Algebras are finite-dimensional over $K$, with
one bilinear product unless specified otherwise. There are no constant
symbols and no standing assumptions of associativity, commutativity
or a unit. A word is a full planar binary tree. Its degree is its number
of leaves. A multilinear identity is an equation $f=0$ in which $f$
is a linear combination of words using the same $d\ge2$ named
variables, each exactly once per word. Evaluations may repeat inputs.
A \emph{class} consists of the finite-dimensional models of any
collection of these identities. Subclasses are defined by adding
identities of the same kind in the same signature. These classes
are closed under subalgebras, quotients and finite direct products.

For a nonzero algebra $A$ generated by a subspace $S$, write $L(A,S)$
for the least $d$ such that words on $S$ of degree at most $d$ span
$A$. The \emph{excess} is $\dim A-\dim S$. With maxima taken over
generated pairs, for integers $1\le k\le N$ and $B\ge0$ set
\begin{align*}
 \Lambda_{\mathcal V}(N,k)&=\max\{L(A,S):A\in\mathcal V,\ \dim A\le N,\ \dim S=k\},\\
 M_{\mathcal V}(B)&=\max\{L(A,S):A\in\mathcal V,\ \dim A-\dim S\le B\}.
\end{align*}
All dimension bounds, including the arguments of $M_{\mathcal V}$,
are integers. All logarithms have base two. The \emph{rate} is
$\sigma(\mathcal V)=\lim_{B\to\infty}B^{-1}\log M_{\mathcal V}(B)$.
It lies in $[0,1]$ by Lemma~\ref{lem:rate}. A class is
\emph{rate-critical} if its rate is positive and every proper
subclass has smaller rate. Write $\mathcal V[f]$ for the subclass
satisfying $f=0$.

\begin{theorem}[Critical rates with a finite integral basis]\label{th:main}
For every integer $a\ge1$ there is a rate-critical class
$\mathcal B_a$ with one binary product over each field $K$.
Put
\[
 R=3\cdot 2^a,\qquad \rho_a=\frac{\log R}{a+2}
                  =\frac{a+\log 3}{a+2}.
\]
The following assertions hold.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every $k\ge1$ and $B\ge0$,
\[
 \log\Lambda_{\mathcal B_a}(k+B,k)=\rho_a B+O_a(1),
 \qquad \log M_{\mathcal B_a}(B)=\rho_a B+O_a(1).
\]
\item Every degree-$d$ multilinear nonidentity $f$ of $\mathcal B_a$
satisfies
\[
 \sigma(\mathcal B_a[f])\le \rho_a-\frac{c_a}{d},\qquad
 c_a=\frac{\log(30/29)}{24(a+1)}.
\]
\item For fixed $a$ there is one finite list of multilinear
identities with integer coefficients that is a basis over every
field. Its degree is at most $96\cdot 2^{a+1}$.
\end{enumerate}
The constants in \textup{(i)} are independent of $k$ and the field.
\end{theorem}

The rates are irrational, since rationality of $\log 3$ would equate
a positive power of two with a positive power of three. They increase
strictly to one, since $\rho_a=1-(2-\log 3)/(a+2)$. The first three
values are approximately $0.86165$, $0.89624$ and $0.91699$.
The parameter changes the identities while the language stays fixed.

The same finite list in part (iii) is interpreted by mapping the
integer coefficients into $K$. A basis generates all the identities in question by linear
combination, renaming variables, substitution of words on disjoint
sets of names and insertion in one-hole word contexts. A context is
a tree with one designated slot for a subtree. This notion of basis
implies a finite definition of the class. We make no assertion about
arbitrary nonmultilinear identities. The degree bound and the
constant in part (ii) are sufficient bounds, with no optimality claim.

\subsection{The table for all parameters}\label{sec:table}

For $i\in\mathbb Z$ put the vectors $s_{0,i},\ldots,s_{a+1,i}$ in
this order and concatenate these lists in increasing order of $i$.
A \emph{window} is the vector space on a nonempty finite interval
of this list. The nonzero products are precisely the following
entries with both inputs and output in the interval.
\begin{equation}\label{eq:table}
 s_{j,i}s_{j,i}=s_{j+1,i}\quad(0\le j\le a),\qquad
 s_{a+1,i}s_{a,i}=s_{0,i+1}.
\end{equation}
Define $\mathcal B_a$ by the common multilinear identities of all
windows. We call $S_j$ the type of $s_{j,i}$ and $S_{j,i}$ its
\emph{lifted type}, which records the integer $i$ as well. Write
$W=S_0$, $U=S_a$ and $V=S_{a+1}$. In particular, for $a=1$ the
identification with \eqref{eq:basic} is
\[
 s_{0,i}=w_{i-1},\qquad s_{1,i}=u_i,\qquad s_{2,i}=v_i.
\]
Throughout the proofs $W_i$ denotes $S_{0,i}$, so at $a=1$ it
refers to $w_{i-1}$. The mass $2^jR^i$ of $s_{j,i}$ increases
strictly along the list and adds under each nonzero product. Hence
every intermediate position in an evaluation on basis inputs lies
between the least input and the output.

We call $S_0,\ldots,S_a$ the main types. Each period has $a$ doublings
between successive main types and one tripling $U_i\to W_{i+1}$
through the intermediate type $V_i$. The distinction matters at a
tripling. Its $V_i$ input may itself be a leaf, in which case the
operation need not triple the length.

\subsection{Related work and proof strategy}\label{sec:background}

The length problem for nonassociative algebras includes sharp
dimension bounds and linear bounds under additional identities
\cite{GK20,GK22}. We use the generating-subspace invariant
of \cite{Li1}. The existence theorem in \cite{Li2} gives minimal
subclasses preserving a positive rate. General rigidity properties
of these classes are studied in \cite{Li4}. One product already realizes
all rates below one in \cite{Li3}, where the systems used to obtain
slow improvement of the generator bound admit no finite multilinear
definition. We ask for an irrational rate together with a finite basis and a
quantitative drop in rate for each new law. We establish all three
properties for the same one-product table.

Minimality and prescribed exponential growth factors have also been
studied for codimensions of polynomial identities \cite{GZ,GMZ}.
Our parameter $\rho_a$ measures length against excess dimension.
In fact the ordinary codimensions here grow at least factorially
(Proposition~\ref{prop:factorial}). In a free commutative medial
groupoid the number of occurrences of a variable at each depth
determines its contribution to a term \cite[Theorem~3.1 and
Lemma~3.2]{JK}. Kelly \cite[Section~1]{Kelly} uses exchanges of
equally coloured subtrees to prove a finite basis theorem.
Here one word contributes a different list of required inputs
for each possible output type. A linear combination must vanish
simultaneously in all these coordinates. For the path comparisons
we use the familiar idea of resolving overlaps in rewriting systems
\cite{Mimram}. We need a version with transfers across tree boundaries,
and an argument for polynomial differences at arbitrarily distant sites.

Section~\ref{sec:profiles} separates the output types by a commutator.
Section~\ref{sec:growth} proves parts (i) and (ii) of
Theorem~\ref{th:main} without using finite basing. Sections~\ref{sec:paths}
and~\ref{sec:lifts} give a uniform degree bound. Section~\ref{sec:integral}
completes part (iii) by an integral calculation independent of the
length argument. In particular, for the table \eqref{eq:basic}, merging
the three labelled operations costs exactly $n+2$ dimensions in the
multilinear quotient for every $n\ge4$.

\begin{lemma}[Length grading and rate]\label{lem:rate}
The maxima above exist, $M_{\mathcal V}(B)\le2^B$, and
$\sigma(\mathcal V)=\inf_{B\ge1}B^{-1}\log M_{\mathcal V}(B)$.
\end{lemma}
\begin{proof}
We recall the argument of \cite{Li1,Li2}. Let $F_i$ be the span of
words on $S$ of degree at most $i$, $F_0=0$. In the associated graded
algebra $\mathcal G=\bigoplus_{i\ge1}\mathcal G_i$,
$\mathcal G_i=F_i/F_{i-1}$, every multilinear identity of $A$ still
holds. On homogeneous inputs, lift to representatives and project to
the sum of their degrees, common to every term. Multilinearity then
suffices. The space $\mathcal G_1$ generates $\mathcal G$, the excess
is unchanged and $L(A,S)$ is the greatest occupied degree, meaning
a degree with nonzero component. Every occupied degree above one is
a sum of two smaller occupied degrees, so each new degree at most
doubles the previous maximum. At most $B$ such degrees occur. The
possible lengths are thus bounded integers, and algebras with zero
product supply admissible pairs.

At excess at most $b+c$, retain $\mathcal G_1$ and the first $b$
vectors of a homogeneous basis above it in order of increasing
degree, or all if fewer. The remaining vectors span an ideal since
products strictly increase degree. The quotient has length at most
$M_{\mathcal V}(b)$ on the image of $\mathcal G_1$. Each retained
vector therefore has degree at most $M_{\mathcal V}(b)$. Their span
together with $\mathcal G_1$ generates $\mathcal G$ at excess at
most $c$. Substitution gives
$M_{\mathcal V}(b+c)\le M_{\mathcal V}(b)M_{\mathcal V}(c)$.
Subadditivity of logarithms proves the assertion.
\end{proof}

\section{Separating output types}\label{sec:profiles}

\subsection{Profiles and the commutator}

Fix a root type $r$ at index zero. The required positions of the
children of an internal vertex are determined by
\begin{equation}\label{eq:back}
 S_{j,i}\longmapsto (S_{j-1,i},S_{j-1,i})\quad (1\le j\le a+1),
 \qquad W_i\longmapsto (V_{i-1},U_{i-1}).
\end{equation}
For a tree $T$ with $n$ distinct named leaves, its \emph{profile}
$p_r(T)$ assigns to each name its required lifted type. Translation
of the root translates every index by the same amount. We also use
$p_r(T)$ for the corresponding basis vector in the space $E_r(n)$
on all realized profiles. The map from words to
$\bigoplus_r E_r(n)$ sends $T$ to the tuple $(p_r(T))_r$ and is
extended linearly.

\begin{lemma}[Testing an identity]\label{lem:test}
The kernel of this map is exactly the space of common multilinear
identities of the windows. A degree-$d$ nonidentity is detected in
a window of at most $d-1$ complete periods, starting and ending
at type $W$.
\end{lemma}
\begin{proof}
At a specified output coordinate the word takes the product of the
required input coordinates. If a coordinate is missing from the
interval take it to be zero. When all are present the strict mass
order ensures that every intermediate position is present. Testing
on the prescribed basis inputs thus isolates the coefficient sum
of that profile for the given root. This also proves independence
over finite fields. Along a branch there are at most $d-1$ internal
vertices and the index drops by at most one per edge. If the root
has type $W$, it is already a period boundary. Otherwise the first
edge does not decrease the index, so we may extend to the next $W$
above the root and still use at most $d-1$ periods. In both cases
start at the $W$ of the least index encountered.
\end{proof}

For example, at $a=1$ and output $W_{i+1}$ the words $(xy)z$ and
$(yz)x$ both require three $U_i$ inputs. At output $V_i$ the
first word requires $x,y$ at $W_i$ and $z$ at $U_i$, while the
second requires $y,z$ at $W_i$ and $x$ at $U_i$. Equality at one
root therefore need not be an identity.

For each $r$ make a graph on the realized $r$ profiles. Join the
profiles of two trees differing by an interchange of children at any
one vertex. Trees of identical profile give the same vertex. Write
$Q_r(n)$ for the quotient of $E_r(n)$ by the span of edge differences.
It has one basis element per connected component. Let $J(n)$ be the
linear span of contextual substitutions of $[x,y]=xy-yx$ in degree
$n$ on distinct names. Its elements are sums of interchange differences.

\begin{lemma}[Pure lifts]\label{lem:pure}
The image of $J(n)$ is the direct sum of the kernels
$E_r(n)\to Q_r(n)$. Each edge difference lifts in its own output
type alone, using integral coefficients.
\end{lemma}
\begin{proof}
An interchange affects the specified profile only at a vertex of
type $W$, since all other pairs in \eqref{eq:back} are equal.
There take the commutator of the two subtrees. It has output only
of type $W$. If $c$ is the pure expression so far and $s$ the
unchanged sibling, use the following continuation for the prescribed
edge towards the root.
\begin{equation}\label{eq:prop}
\begin{array}{ccc}
\toprule
 \text{type of }c & \text{output} & \text{expression}\\ \midrule
 S_j\ (0\le j<a)&S_{j+1}&cs\\
 U&V&cs\\
 U&W&sc-cs\\
 V&W&[c,s]\\
\bottomrule
\end{array}
\end{equation}
Indeed, $U$ on the left can only produce $V$, so subtraction in
the third row cancels precisely the $V$ component. At $V$ the
reverse product vanishes. These statements include characteristic
two. Where the required child types coincide the two orders give
the same designated coordinate. Propagation thus gives the required
difference with no other output type, still in $J(n)$. The reverse
inclusion follows from the definition of $J(n)$.
\end{proof}

Call a substitution of $G_j$ a \emph{guard} of type $S_j$, where
\begin{equation}\label{eq:guards}
 G_0=[x,y],\qquad G_{j+1}=G_j z_{j+1}\quad(0\le j\le a).
\end{equation}
Use distinct names on disjoint inputs. We also allow sums of guards
of the same type. A guard takes values only in the span of its type
on each window. Each row of \eqref{eq:prop} returns a guard, after
linear expansion if needed. A guard is an ordinary polynomial in
the given multiplication.

\subsection{Which differences lift?}

Let $H_j(T)$ be the list of sets of names at depths $1,\ldots,j$,
counting edges from the root. The empty list $H_0$ imposes no
restriction. Put
\[
 D=2^{a+1},\qquad N_a=3D.
\]

\begin{lemma}[Components]\label{lem:components}
For $n\ge N_a$, two trees give the same basis vector in $Q_{S_j}(n)$
exactly when their $H_j$ agree. The $W$ graph is connected whenever
$n>D$. For $a=1$ it is connected also for $n=2,3$, and at $n=4$ its
components are the three pairings of the names in the unrooted tree.
\end{lemma}
\begin{proof}
\emph{Changing the root.}
Ignore the left and right order by using interchanges. Regard the
tree as an unrooted trivalent tree with the root inserted on an edge.
For output $W$ the three slots of $((AB)C)$ are all required at the
same lifted type $U$. A cyclic permutation and an interchange therefore
give $A(BC)$. We may move the root to any other edge, with arbitrary
subtrees in the slots.

\emph{Regrouping four branches.} For $n>D$ fix an internal edge
$vx$ in the unrooted tree. One side has a path of length at least
$a+1$ from its incident endpoint away from the edge, since two
binary trees of height at most $a$ have at most $D$ leaves in total.
Call that endpoint $v$. Insert the root in edge $a+1$ of this path
counted from $v$. Then $v$ has depth $a+1$. Choose the $U$ child of
the new $W$ root towards $v$. The next $a$ descents through equal
pairs lead to type $W$ at $v$. Put $x$ in its $V$ slot. The two
branches at $x$ and the other branch below $v$ are now interchangeable
$U$ slots at the same index. Permuting them by equality of profiles
effects either regrouping at $vx$ with the branch towards the temporary
root fixed.

Such regroupings connect the labelled unrooted trees. To bring two
specified leaves together, regroup across the first internal edge
of their path to shorten it by one edge. Once they form a pair,
treat it as one branch and repeat to build the desired tree.
At each stage the moves on the contracted tree are performed on the
original $n$-leaf tree with the formed pairs carried intact.

\emph{Small $W$ trees when $a=1$.}
Rerooting handles two and three leaves. With four leaves, insert
the root at the central edge or at a terminal edge, with either order.
At output $W_1$ the possible multisets of requirements are
\[
 \{U_0,U_0,W_0,W_0\},\qquad
 \{V_0,W_0,V_{-1},U_{-1}\}.
\]
In the first case the equal pairs are the unrooted pairs. In the
second they are $\{V_0,W_0\}$ and $\{V_{-1},U_{-1}\}$, as follows
by \eqref{eq:back}. Thus both identical profiles and interchanges
preserve the pairing. Rerooting connects all trees of a fixed pairing.

\emph{Other roots.}
From $S_{j,0}$ the first $j$ descents are through equal pairs
ending at $W_0$. No deeper position can have one of these lifted
types by strict decrease of mass. Identical profiles and interchanges
therefore preserve $H_j$. Conversely, permute positions at each
exposed depth by equality of profiles, working downwards, to align
all the shallow leaves and the remaining nonleaf $W_0$ positions.

With several nonleaf $W_0$ positions we may exchange any two names
in different such trees. Reroot each so that the chosen leaf is its
$V$ child, and exchange the two $V$ positions by equality of profiles.
This generates all permutations, even within one tree by borrowing
a name from another. To transfer one leaf from a tree of size at
least three to one of size at least two, expose a pair as the $V$
child of the former and a single leaf as the $V$ child of the latter.
Every trivalent tree of size at least three has such a pair.
Exchanging these positions transfers one leaf.

Reduce all but one of the nonleaf $W_0$ trees to pairs. If there
are $p$ shallow leaves and $q$ nonleaf positions, $p+q\le D$, so
the last tree has size $n-p-2(q-1)\ge n-2D+2>D$ when $n\ge N_a$.
Thus the $W$ result applies in that tree. All the others have size
two, and the chosen names can be placed as desired. Reducing two
trees with the same shallow data to this form and reversing one
of the reductions proves sufficiency.
\end{proof}

The five-leaf threshold for $W$ when $a=1$ resembles the conclusion
of \cite{HJM} for groupoids satisfying $(xy)z=y(zx)$. Our connectivity
is in one quotient of the profile space. The displayed groupoid law
fails in \eqref{eq:basic}, as is seen by taking $x=y=z=u_i$.

By Lemmas~\ref{lem:pure} and~\ref{lem:components}, in degree $n\ge N_a$
the image of words modulo the image of $J(n)$ has a basis indexed by
$H_{a+1}$. Indeed the $V$ coordinate distinguishes these lists and
each list determines all the other components. We use this conclusion
twice, first to bound length and then to generate the identities.

\section{Length and the cost of a new identity}\label{sec:growth}

We prove parts (i) and (ii) of Theorem~\ref{th:main}. In fact write
$B=m(a+2)+r$ with $0\le r\le a+1$. In the window from $W_0$ through
$S_{r,m}$, the first vector generates every successive vector. The
masses give a grading generated in degree one, so the final basis
vector first appears at length $R^m2^r$. Adjoin $k-1$ independent
annihilator generators by direct sum. The excess is exactly $B$ and
\[
 \log M_{\mathcal B_a}(B)\ \ge\
 \log\Lambda_{\mathcal B_a}(k+B,k)\ \ge\
 \rho_a B+(1-\rho_a)r .
\]
The upper bound has three steps. We first find a commutator from
which we can follow a path of specified types. We then count the
dimensions needed along that path. Finally we show that efficient
parts of the path recover entire windows, including the order of
multiplication.

\subsection{The first visible commutator}

Let $\mathcal G$ be the length grading of any generated member of
$\mathcal B_a$, with actual excess $B'\le B$ and length $L$.
Choose a linear functional on $\mathcal G_L$ nonzero on an evaluation
of a word of length $L$ on degree-one inputs. Call a commutator
$[b,c]$ \emph{visible} if the functional is nonzero on that
commutator in some monomial context. Here $b,c$ and all side inputs
are words on degree-one inputs and the full expression has degree
$L$. Formal leaves can always be named separately before evaluation.

A comb is a tree formed by successively attaching one leaf to a
single tree, starting with a leaf. In degree $n\ge N_a$, modulo
$J(n)$ and the identities of $\mathcal B_a$, any word can be replaced
by one containing a comb on at least $n-2D+2$ inputs. Indeed, keep
$H_{a+1}$, leave a pair in all but one nonleaf position at depth
$a+1$ and put a comb in the last. There are $p$ shallow leaves and
$q\ge1$ nonleaf positions with $p+q\le D$, so $p+2(q-1)\le2D-2$.
The replacement follows from the conclusion of Section~\ref{sec:profiles}.
Since the inputs have degree one, a nonzero evaluation of this comb
occupies every degree from two to its number of leaves.

If no commutator is visible, the replacement preserves the functional
value, and $L\le B'+N_a-1$, including $L<N_a$. In particular
\begin{equation}\label{eq:comm}
 L\le B'+N_a-1 \quad\text{for every commutative member.}
\end{equation}
Otherwise choose a visible $[b,c]$ of least total degree $t$. Apply
the replacement inside the larger of $b,c$ if its degree is at least
$N_a$. All introduced commutators have degree less than $t$ and their
contributions vanish under the functional after expansion of the
outer context. The replaced input must evaluate nontrivially,
since the full functional value is still nonzero. Thus there are at least $t/2-(N_a-1)$ occupied degrees
strictly between one and $t$. This inequality is trivial if the
larger degree is smaller than $N_a$.

\subsection{A marked tree and its path}

Treat $[b,c]$ as one marked input of type $W$ and degree $t$.
Decompose its context into polynomials of specified output types
using \eqref{eq:prop}, retaining a term on which the functional is
nonzero. To see the decomposition at one edge, for a marked
expression $g$ of type $U$ in the right slot write
$sg=gs+(sg-gs)$. These terms have types $V$ and $W$. At every other
edge there is at most one continuation, with zero for a $V$ on
the right. These are identities on the windows after guard insertion
and hence hold in $\mathcal G$.

The retained polynomial is represented by a tree with a marked
leaf, a prescribed output and all types and indices determined
backwards. It uses the continuations on the path from the mark and
ordinary products elsewhere. At the designated output its value
in each window is the product of the required ordinary leaf
coordinates and the required coordinate of the marked commutator.
This follows from \eqref{eq:prop} and the mass order. Consequently
we may change the tree while preserving the output and all lifted
leaf data, including the mark, and recompute the continuations.
The resulting polynomial agrees on all windows and thus in
$\mathcal G$. This argument uses no type projections on $\mathcal G$.

Trace a descending path from the root. If the root is $V$, begin at
its larger child, comparing numerical degrees. We keep the entire
marked polynomial throughout, even if the chosen path misses the
mark. A nonleaf main vertex other than $W$ is a doubling. At an
internal $W$ vertex there are two possibilities.
\begin{enumerate}
\item In a \emph{full tripling} the $V$ input is internal. The
pattern $((xy)z)$ has three slots of the same lifted type $U$.
Permute a largest input into the first slot and follow it. The
change preserves the full polynomial by the preceding argument.
\item In a \emph{short step} the $V$ input is a leaf. It is ordinary
since the mark has type $W$. Follow the right child. The step adds
one to its degree.
\end{enumerate}
At a doubling follow a largest child. Stop at a leaf or the mark.
After all permutations expand the continuation formulas once.
At least one summand evaluates nontrivially. Each summand only
reverses orders at some vertices, leaving all subtree degrees
unchanged. Thus one evaluation witnesses \emph{all} the degrees
used below, as well as the nonzero products between them.

Read the resulting path upwards, recording main degrees
\[
 n_0<n_1<\cdots<n_h,\qquad n_0\in\{1,t\},\qquad L/2\le n_h\le L.
\]
The main steps form a consecutive segment of the periodic sequence
of $a$ doublings and one tripling. Write $u$ for the number of
doublings, $v$ for the number of tripling phases, and $z$ for the
number of short steps among the latter, so $h=u+v$. The ratios are
at most two and three for doublings and full triplings. Each full
tripling requires an additional intermediate degree
\begin{equation}\label{eq:inside}
 n_{i-1}<s_i=n_{i-1}+\deg y\le 2n_{i-1},\qquad s_i<n_i .
\end{equation}
These lie in disjoint open gaps. Set aside one dimension for each
$n_i$ with $i\ge1$ and each such $s_i$. For example, when $a=1$ the exact path from $W_0$ to $W_1$ has
main degrees $1,2,6$. Its tripling uses the further degree $4$.
Thus two main steps have used three dimensions above degree one.
In general the unused excess is
\[
 E=B'-(u+2v-z)\ge0 .
\]
If $n_0=t$, the earlier occupied degrees from the comb lie below
the path. Thus in either case $n_0\le 2E+2(N_a-1)$, also when $h=0$.

\subsection{The loss estimate}

A doubling or full tripling is \emph{slow} if its ratio is at most
$2-1/10$ or $3-1/10$, respectively. Write $y_0$ for the number of
slow steps. Each loses at least $\delta=\log(30/29)$ from the
largest possible logarithmic gain. The product of the short-step
ratios is at most $z+1$, since the input degree at the $j$th such
step is at least $j$. Write $\lambda=\log 3$. Periodicity gives
$u+\lambda v=\rho_a(u+2v)+O_a(1)$, since only the two ends can
contain incomplete periods. Hence
\begin{align*}
 \log L &\le 1+\log n_0+u+\lambda(v-z)+\log(z+1)-\delta y_0\\
 &\le \rho_a B'-(\lambda-\rho_a)z-\rho_a E-\delta y_0
              +\log n_0+\log(z+1)+O_a(1).
\end{align*}
We have $2\delta<\min\{\rho_a,\lambda-\rho_a\}$, since
$\rho_a\ge\rho_1$ and $\lambda-\rho_a>\lambda-1$.
Using $n_0\le2E+2(N_a-1)$, absorb the logarithms into half the
corresponding linear losses and a constant. With $H=z+E+y_0$ this gives
\begin{equation}\label{eq:loss}
 \log L\le \rho_a B'+C_a-\delta H .
\end{equation}
Together with the linear estimate when no commutator is visible,
this proves (i).

\subsection{Recovering an ordered window}

\begin{lemma}[Recovery of ordered windows]\label{lem:recover}
After discarding at most $4(1+H)$ main steps, each remaining consecutive run
has exact ratios, one-dimensional components at the main degrees and
at the indicated intermediate degrees, and no other occupied degrees
in the run. After trimming to full $W$-to-$W$ periods and omitting at
most two leading periods, each nonempty remainder gives a window
of \eqref{eq:table} as a subquotient of $\mathcal G$.
\end{lemma}
\begin{proof}
Discard the first step, every short or slow step and the immediate
successor of each short or slow step. At a remaining step with prescribed multiplier $m=2$ or
$3$, all $m$ main inputs have degree at most $n_{i-1}$ and their
sum exceeds $(m-1/10)n_{i-1}$. If the ratio is inexact some input
has degree strictly between $0.9n_{i-1}$ and $n_{i-1}$. It lies
in $(n_{i-2},n_{i-1})$, since the preceding ratio exceeds $1.9$.
If the preceding step was a full tripling, its reserved intermediate
degree is at most $2n_{i-2}<(2/2.9)n_{i-1}$. The extra input
therefore uses one of the $E$ dimensions. Distinct such steps use
different preceding gaps. Discard those at most $E$ steps.

At most $E$ reserved degrees have higher-dimensional components and
at most $E$ gaps between consecutive reserved degrees contain other
occupied degrees. Discard every step whose closed interval
$[n_{i-1},n_i]$ meets such a degree or contains such a gap. A degree
affects at most two steps. The first step has already been discarded,
so no assumption on the dimension at $n_0$ is needed. The total number of discarded steps is at most
\[
 1+2(z+y_0)+E+2E+E\le4(1+H).
\]

Trim a surviving run to complete periods. Quotient out the components
above its last degree and take the subalgebra consisting of the
components from its initial degree upwards. Positivity of degrees
justifies both operations. Each retained component is a line. For
a product with larger input degree $n$ a main degree, the next
occupied degree, if any, is $2n$, so both inputs must have degree
$n$. For larger input degree $2n$ at an intermediate line the next
degree is $3n$ and the following one, if present, is at least $6n$.
The smaller input must therefore have degree $n$. This leaves only
the products of \eqref{eq:table} and the reverse order at a tripling.
The nonzero expanded evaluation gives all squares and at least one
order at each tripling.

These lines are generated by the initial line. Their degrees divided
by the initial degree give a grading generated in degree one.
If the first two periods exist and their truncation is commutative,
\eqref{eq:comm} gives
\[
 R^2\le 2(a+2)+N_a-1=2a+3+6\cdot 2^a.
\]
This is impossible because $2a+3\le3\cdot2^a$ and $R^2=9\cdot4^a$.
Thus a $W$ line within these periods is spanned by a nonzero
commutator. Indeed, the only possibly unequal products in opposite
orders are the ones yielding such a line. If there are fewer than
two periods we may discard them all.
Starting with that $W$ line, successive squares span the following
lines by values of $G_1,\ldots,G_{a+1}$ from \eqref{eq:guards}.
Indeed one may use a vector already obtained as the next right input.
The identity $G_aG_{a+1}=0$ on disjoint sets of variables holds on
every window, hence in this subquotient. It forces $UV=0$ here.
Thus $VU$ is nonzero and spans the next $W$ line by a commutator.
Continuing in this way and taking the nonzero products as basis
vectors gives exactly the ordered table.
\end{proof}

\subsection{The quantitative gap}

Suppose that $f=0$ is imposed, where $f$ is a degree-$d$ nonidentity
of $\mathcal B_a$. The length grading and its subquotients inherit
this identity. By Lemma~\ref{lem:test} some window of at most $d-1$
periods violates it. Any longer complete window has that window as a
truncation after translation. Consequently each surviving run in
Lemma~\ref{lem:recover} contains at most $d-2$ periods after recovery.
Before recovery it has in addition at most two discarded periods
and two incomplete ends. Its length in main steps is at most
$P=(a+1)(d+2)$. There are at most $4(1+H)$ discarded steps and
$5(1+H)$ runs. Hence
\begin{align*}
 h&\le (4+5P)(1+H),\\
 B'=u+2v-z+E&\le2h+E\le(9+10P)(1+H)\le24(a+1)d(1+H),
\end{align*}
using $a\ge1$, $d\ge2$. Substituting the resulting lower bound for
$H$ into \eqref{eq:loss} yields
\[
 \log L\le\left(\rho_a-\frac{\delta}{24(a+1)d}\right)B'
                 +C_a+\delta.
\]
The slope is at least $\rho_a/2$, so we may replace $B'$ by $B$ and
include $L\le B'+N_a-1$ by increasing the constant independently of
$d$. This proves (ii). Every proper subclass must impose at least
one such nonidentity, which proves rate-criticality.

\section{Two path lemmas for the finite basis}\label{sec:paths}

A profile controls a single output. A polynomial identity has to
vanish at every output at once. We first describe how to connect trees
of identical profile at a fixed output. Then we give a larger system
of moves that preserves only the shallow data. Its paths will let us
lift differences one output at a time.

\begin{lemma}[Exchanges at one output]\label{lem:exchange}
Prescribe a lifted root. Any two trees with identical profiles at
that root can be joined by replacements on patterns of at most six
slots. At the root of each replacement the two patterns assign the
same lifted type to every transported slot.
\end{lemma}
\begin{proof}
Fix the lifted root. We use induction in descending order of mass,
simultaneously for all trees with this root. We show that any two
positions of the same lifted type can exchange their contents,
keeping all other branches fixed. The construction treats the two
contents as arbitrary subtrees. These positions are incomparable by strict mass
decrease. A local exchange displays the paths from their lowest
common ancestor, with the terminal positions and every off-path
branch treated as single slots. Swapping the two terminals preserves
their requirements. The number of slots is one more than the number
of displayed internal vertices.

Fix the two targets at level $i$. We find a higher lifted type $P$
through which both routes pass, at distance at most two from the
targets. If the routes use distinct $P$ positions, we require the
existence of a sibling pair of $P$ positions somewhere in the tree.
\begin{enumerate}
\item For $S_{j,i}$ with $j<a-1$, take $P=S_{j+1,i}$. Each occurrence
of $P$ other than the root belongs to an equal pair.
\item For $S_{a-1,i}$ take $P=U_i$ if a sibling pair of $U_i$ occurs
or only one $U_i$ occurs. Otherwise every $U_i$ has parent $W_{i+1}$,
since an internal $V_i$ would give such a pair. Take $P=W_{i+1}$.
\item For $U_i$ or $V_i$ take $P=W_{i+1}$. A route to $U_i$ may pass
through $V_i$. If the root is itself $V_i$, two $U_i$ targets are
already siblings and can be exchanged directly.
\end{enumerate}
These exhaust the possibilities by \eqref{eq:back}. A nonroot
$W_{i+1}$ always belongs to an equal pair, since $a\ge1$.

For targets in distinct $P$ subtrees, use the induction at the
larger mass of $P$ to move the two subtrees to a sibling pair.
Exchange the targets there and undo the preliminary permutation,
carrying the changed contents. Within a single $P$ subtree exchange
the targets directly. The local pattern has at most $1+2\cdot2=5$
internal vertices. The induction applies to arbitrary transported
subtrees, so the inverse operation remains available. Only finitely
many masses lie between the root and any given target.

Now align the trees from larger to smaller mass. At each mass the
positions are determined by the already aligned internal vertices,
since a lifted type has a unique expansion. The profile prescribes
the exact named leaves there. Place them by exchanges, leaving the
other positions internal. This ends when all leaves are aligned.
\end{proof}

The lemma concerns replacements at one specified output. The bound of six applies
to these local patterns. A bound for the identity basis requires
further comparisons.

\subsection{Paths with a fixed number of trees}

A chunk in the next lemma is simply one tree in an ordered forest.
A slot may hold an arbitrary subtree. A diagram compares two paths
with common endpoints, and a square compares the two orders of two
moves.

\begin{lemma}[Paths of binary forests]\label{lem:forest}
Fix $q\ge1$ and take $q$ ordered nonempty chunks, each a full planar binary
tree, with $m\ge q+2$ leaves in total, all distinctly named. Use the following moves in
either direction, with letters standing for arbitrary subtrees.
\begin{enumerate}
\item Inside a chunk use $(AB)C\leftrightarrow A(BC)$ and
$AB\leftrightarrow BA$ at any vertex.
\item Across adjacent chunks use $(AB)\mid C\leftrightarrow A\mid(BC)$.
\end{enumerate}
On each fixed set of leaf names the graph is connected. All loops are
generated by bounded diagrams and independent squares, allowing
cancellation of a move with its inverse. A bounded diagram is either
a loop inside one tree inserted in a common context, or a loop starting
at the tops of the chunks. In each case one substitutes arbitrary
subtrees for the named slots of a diagram from a finite list depending only on $q$.
One can take at most $q+4$ slots for a top diagram and at most four
for an internal diagram. An independent square interchanges moves
in separate subtrees or a move with another inside a slot which it
transports intact. Two moves across boundaries need only the top
diagrams.
\end{lemma}
\begin{proof}
In speaking of generation we may replace a subpath by the other
side of a diagram, in either direction. We may use all equal-endpoint
comparisons on bounded skeletons of the stated sizes. Indeed there
are finitely many graphs of those sizes up to renaming, and in
each connected component the loops of the edges off a spanning tree
suffice. An internal comparison uses only the slots below the common
root of the comparison. In a top comparison an uninvolved chunk
counts as one slot.

First retain leaf order. In this paragraph $m\ge q$ suffices.
Orient the rotations
$(AB)C\to A(BC)$ and transfers $(AB)\mid C\to A\mid(BC)$ as written.
The potential
\[
 \sum_{v\ \mathrm{internal}} |\text{left child of }v|
      +\sum_{i=1}^q(q-i)|T_i|
\]
decreases by $|A|$ for either move, where $T_i$ is the $i$th
chunk and bars count leaves. For a transfer the first sum changes
by $|B|-|A|$ and the second by $-|B|$. The only terminal forest has
one leaf in each of the first $q-1$ chunks and a right comb in the
last. Reductions commute on independent squares. After excluding
moves wholly in transported slots, the possible overlaps are
\[
 (((AB)C)D),\qquad ((AB)C)\mid D,\qquad
 (AB)\mid(CD)\mid E .
\]
The two reductions extend respectively to $A(B(CD))$,
$A\mid B(CD)$ and $A\mid B\mid C(DE)$ by the oriented moves.
These are bounded diagrams. Transfers on disjoint pairs of chunks
also commute on the top skeleton with at most $q+2$ slots. Induction
on the potential, comparing the first two choices and then their
continuations to normal form, proves that all forward reductions
to normal form agree modulo the diagrams. Joining an edge to a
reduction of its endpoint now gives the same conclusion for arbitrary
order-preserving paths using these moves and their inverses.

Now allow swaps. A swap with a composite left argument decomposes
into two smaller swaps by the internal comparison
\[
 (AB)C\to A(BC)\to A(CB)\to(AC)B\to(CA)B\to C(AB).
\]
A composite right argument uses the reverse comparison with the
blocks relabelled. Induction reduces all swaps to transpositions
of sibling leaves. Each adjacent pair in the ordered leaf list
can be made siblings. Indeed, treating it as a single slot leaves
$m-1\ge q$ slots to distribute among $q$ nonempty trees, and we
can reach this arrangement by order-preserving moves. This also
proves connectivity.

Any two ways of exposing an adjacent transposition agree up to
the diagrams. Contract the sibling pair to one slot in both forests
and join the contracted forests by an order-preserving path. Lift
the path with the pair intact. The swap commutes with every lifted
move by an independent square, and the order-preserving paths at
both ends are unique up to the diagrams already considered.

It remains to compare sequences of adjacent transpositions. Their
defining relations are involutivity, the braid on three consecutive
letters and commutation at distance at least two. For the braid,
put the three letters into one subtree. For commutation put the two
pairs into two disjoint subtrees. Both arrangements are possible
because $m-2\ge q$ after contraction. The braid is an internal
diagram on three slots, and the two pair swaps commute independently.
Cancellation gives involutivity. The adjacent-transposition
presentation of the symmetric group now proves the assertion on
all loops.
\end{proof}

\subsection{Trees with fixed shallow leaves}\label{sec:frames}
Work in degree $n\ge N_a$. Put $h_r=j$ for $r=S_j$. The shallow
data for type $r$ are $H_j$, which index the components in
Lemma~\ref{lem:components}. Fix one choice of these data.

Display the tree down to depth $h_r$, keeping the indicated leaves.
Every other position at depth $h_r$ is a nonleaf. Display its two
children as slots for arbitrary nonempty trees. This gives an upper
part of bounded size, called the frame, and an ordered list of
$q\le 2^{a+2}$ nonempty chunks. The number $q$ depends only on the data.
For $W$ the frame is just the root with its two children as slots.
If $p$ is the number of shallow leaves then $p+q\le 2^{a+2}=2D$.
Consequently the chunks have $m=n-p\ge q+D\ge q+2$ leaves in total.
This slack lets us use only transfers at chunk boundaries.

Use the forest moves of Lemma~\ref{lem:forest}. Also allow any
change of frame preserving the shallow data and the ordered list
of chunks. Call moves in a chunk internal, and call the frame
changes and moves across chunks top moves. This graph is connected.
Its loops are generated by bounded diagrams and independent squares
in the sense of the lemma, with top diagrams now including the
frame. Indeed frame changes give a finite complete graph, whose
triangles suffice, and commute with forest moves by carrying the
ordered chunks unchanged. The comparison with a move across chunks
is bounded at the top, and the comparison with a move inside a
chunk is an independent square. These facts reduce to the forest
lemma. In this description a move has a pattern of bounded size
at its site, the site being the full root for a top move. An internal
move has as site the root of its rotation or interchange.

\section{Lifting paths by bounded identities}\label{sec:lifts}

\begin{theorem}\label{th:basis}
For each $a\ge1$ the common multilinear identities of the windows
of \eqref{eq:table} have a finite multilinear basis of degree at
most $32N_a$ over every field, where $N_a=3\cdot2^{a+1}$.
\end{theorem}

The proof constructs a polynomial for each move at fixed shallow
data. Its image will be the specified profile difference in just
one coordinate. We must show that two paths with the same endpoints
give the same polynomial modulo identities of bounded degree,
even when the sites of two moves are arbitrarily far apart.

\subsection{Calculus of pure expressions}

Set $N=N_a$. A \emph{skeleton} displays part of a tree with distinct
placeholders for the omitted subtrees. Its size is the number of
leaves, including the placeholders. Write $\equiv$ for congruence
modulo the consequences of the window identities of degrees at most
$32N$. A bounded comparison tests equality on windows with at most
$32N$ distinct variables, before arbitrary substitutions on disjoint
sets of names and insertion in a context. There is no restriction on
the sizes of the substituted trees. We keep track of the skeleton
sizes at the end of the proof.
Use the guards \eqref{eq:guards}. Each has at most $a+3$ inputs
before substitution. A guard can be propagated to a prescribed
root type through any one-hole context $C$. At the hole check the type
prescribed from the root by \eqref{eq:back}. A mismatch gives zero.
Otherwise use \eqref{eq:prop} up the path, with the untouched sibling
at each step. Denote this linear operation by $P_r(C;g)$ for a guard
$g$ and desired root type $r$. At every step the expression is again
in guard form. All formulas apply simultaneously at every root index.

Here are three rules for this operation.

\begin{enumerate}
\item One has $C[g]\equiv\sum_r P_r(C;g)$. Propagation through
composed contexts factors through the unique required type at the
intermediate hole. Indeed at a single edge the decomposition follows
from the ordered table after inserting one of the displayed
guards, with the sibling a single variable. Induction gives the
formula along the path. The factorization follows directly from
the choice of types.
\item For a bounded pair $A,B$ on the same names whose $r$ profiles
belong to the same component, choose a sum of guards $D_r(A,B)$
realizing $p_r(A)-p_r(B)$ in type $r$ alone, as in Lemma~\ref{lem:pure}.
The zero lift may be taken for an identical profile. Any two choices
agree modulo $\equiv$ on that bounded skeleton. If all the
differences lift then
\[
 A-B\equiv\sum_r D_r(A,B).
\]
These are bounded comparisons, including when the chosen expressions
involve many summands, since each monomial uses the same set of
variables once.
\item For an individual placeholder $x$ of such a bounded pair and
a guard $g$, one has
\begin{equation}\label{eq:insert}
 D_r(A,B)\big|_{x=g}\ \equiv\ P_r(A_x;g)-P_r(B_x;g),
\end{equation}
where the subscript $x$ changes that occurrence into the hole.
Indeed insert the corresponding abstract guard in $x$, leaving
all other placeholders as variables. The two sides are equal on
the windows by projection onto the $r$ coordinates. The comparison
increases the size of the skeleton by at most $a+2$ variables.
It extends to sums by linearity.
\end{enumerate}
All operations after a comparison preserve the congruence. In
particular, if two expressions have been compared as guards of
a common type, propagation along a further path applies the same
linear context to both.

\subsection{Lifting a move}\label{sec:cut}

For a move $T\to T'$ in the graph at fixed shallow data for $r$ we
define a pure difference $d_r(T,T')$. Put $M=N-2$.
At a top move display its bounded pattern including the entire frame.
At an internal move display the pattern and $M$ successive ancestors
of the site, stopping if the full root is reached. Collapse off-path
branches and transported subtrees to single placeholders. A top
frame retains its named shallow leaves. If $M$ ancestors were
displayed, the move itself has at least two slots and every ancestor
adds one, so there are at least $N$ slots. Otherwise the display
extends to the full root. Only in this case, including top moves,
refine corresponding placeholders on both sides as necessary until
at least $N$ slots are present. This is possible because they now
cover all $n$ leaves.

When $M$ ancestors are displayed, $M\ge a+1$ and the changed vertex
is internal on both sides. All shallow data of the displayed pair
agree for every type. Thus every coordinate difference lifts there.
If fewer ancestors were available, only the specified root type is
required and its shallow data agree. By Lemmas~\ref{lem:components}
and~\ref{lem:pure} we may perform the following construction.

Denote the displayed pair by $A,B$ and the common context above it by $C$.
Use the required type $s$ at its root, take $D_s(A,B)$, substitute
the actual subtrees and propagate through $C$ to type $r$. This is
$d_r(T,T')$. On the windows it has just the specified difference
$p_r(T)-p_r(T')$.

\begin{remark}[Why extend the cut?]\label{rem:cut}
For $a=1$ consider the rotation between
$((((xy)z)b)c)$ and $(((x(yz))b)c)$, with each tree inserted into
$(((\,\cdot\, D')e)f)$, where $D'$ is any tree on five further
names. This gives $12=N_1$ leaves. At full output $U$, the five-leaf subtree
again has type $U$. Stopping two ancestors above the rotation gives
only five leaves. Its nonleaf $W$ child has pairings $xy\mid zb$
and $yz\mid xb$ on the two sides. These are different $W$ components.
At the local $U$ root the only shallow leaf is $c$, so any interchange
or equality of profiles induces an interchange or equality within the
other child, up to reversing the root order.
The equality of the shallow data at the cut would therefore be
insufficient. The longer cut supplies the needed number of slots.
\end{remark}

\begin{lemma}[Comparison on a common skeleton]\label{lem:compare}
A move lift may be computed on a larger common display by refining
transported slots or taking additional ancestors, provided the
specified component lift exists there. On a path displayed on one
skeleton, with the same outer context throughout, the lifts sum to
the pure endpoint difference at the required type on that skeleton,
followed by substitution and outer propagation. Here we use common
displays of size at most $16N$, with at least $N$ leaves and matching
shallow data at the required type at each step.
\end{lemma}
\begin{proof}
For a single move compare its defining cut with the new display.
Take the union of their exposed splits, matching transported slots
by name. The union has size at most the sum of the two sizes. On this
union the two lifts, after the necessary substitutions and propagation
to its root, are pure of the same type with the same profile
difference. This follows from the factorization in Rule 1 and the
definition of a pure lift. Their equality is therefore a bounded
comparison. Reinsert the omitted subtrees and propagate above the
union to obtain equality modulo $\equiv$.

Apply this argument separately to each edge of the path, comparing
each defining cut directly with the one common display. On that
display all successive projections telescope, so the difference
between their sum and a lift of the endpoint difference vanishes on
the windows. This last test also uses only the variables of the common
display. Substitution and propagation are linear in the displayed
polynomial. In particular a closed path gives zero, and reversing a
move changes its sign. No union over the length of the path is needed.
\end{proof}

Apply the lemma first to the bounded diagrams of
Lemma~\ref{lem:forest} and Section~\ref{sec:frames}. For an internal
diagram include $M$ ancestors of its common root, stopping at the
full root. With all $M$ ancestors present, every step preserves all
shallow data of the enlarged skeleton. On reaching the full root
earlier we need only the prescribed shallow data. For a top diagram
display the frame. As before, if the full root is present, refine
common slots as needed to reach $N$ leaves.

\subsection{Independent squares}
We prove the cancellation around every independent square. The
point is to avoid comparing an identity on a skeleton of unbounded
diameter. We give the details for both relative positions of the
two sites.

First suppose one move is inside a placeholder transported intact
by the other. If the distance between sites is bounded, display the
two patterns and the path between them, taking off-path subtrees as
placeholders. Include the prescribed ancestors of the upper site,
or the frame for a top move, and use the same refinement rule.
Lemma~\ref{lem:compare} applies.
Otherwise display a bounded skeleton $A,B$ for the outer move, with
the affected inner placeholder $x$ left intact at its lower cut.
If the frame needs refinement, follow the common transported branch
only as far as necessary. For sufficiently separated sites there is
room below $x$ to display the inner move with $M$ ancestors without
leaving that slot. Its two versions $J,J'$ have lifts in every type.
Write $C$ for the possibly long context from $J$ up to the cut $x$.
In the following formulas the substitutions at all other slots are
understood. Rules 1 and 2 give
\begin{equation}\label{eq:cutsum}
 C[J]-C[J']\equiv\sum_{t} g_t,\qquad
 g_t=\sum_s P_t\bigl(C;D_s(J,J')\bigr).
\end{equation}
Each $g_t$ is a sum of guards of type $t$. At the upper skeleton
let $r'$ be the required type. The difference between the two
outer lifts is congruent to the value of $D_{r'}(A,B)$ with $x$ replaced by
$\sum_t g_t$. By \eqref{eq:insert} this is congruent to
\[
 \sum_t\bigl(P_{r'}(A_x;g_t)-P_{r'}(B_x;g_t)\bigr).
\]
By the factorization in Rule 1 these are precisely the two inner
lifts with opposite signs. A common propagation to the full root
preserves equality. Notice that the required type at $x$ is allowed
to differ in $A$ and $B$.

Now suppose the two sites lie in separate branches below their
lowest common ancestor $v$. These moves are internal. If both
distances to $v$ are bounded, the same bounded comparison applies.
If just one branch is long, keep the short branch and $v$ in the
upper skeleton, adding up to $M$ ancestors above $v$ and applying the same
refinement rule if the full root is reached.
Treat the long branch as the transported slot $x$, unchanged by
the upper move. Formula~\eqref{eq:cutsum} and Rule 3 give
exactly the preceding argument. Finally suppose both branches are
long. Immediately below $v$ write their differences as sums of
guards $\sum_t g_t$ and $\sum_t h_t$ by \eqref{eq:cutsum}.
The change in the left lift when the right branch changes is
congruent to its one-edge propagation with the right sibling replaced by
$\sum_t h_t$. The analogous statement holds with sides reversed.
For each pair of guards these expressions agree because each projects
their ordered product to the required type at $v$.
This is a bounded comparison on two abstract guards, with at most
$2(a+3)$ variables. Summation and common propagation give the square.

For definiteness use a cutoff of $5N$ edges. A single internal
pattern has at most $M+3=N+1$ slots before refinement. A top
pattern has at most $2^{a+2}+2$ slots including the shallow leaves,
since the frame before a move has at most $2^{a+2}$ terminal
positions. Refine only up to $N$ when needed. Thus the distance
from the move site to any cut in a single pattern is less than
$2N$. For a nested pair one may measure separation on the shorter
of the two routes before and after transport. Their lengths differ
by a bounded amount. With one long and one short branch, display
the short one sideways from $v$, leaving the long branch available
for its own cut. No step bounds the size of a substituted word.

It follows from the forest lemma and the frame description that the
sum of $d_r$ along a path depends modulo $\equiv$ only on its endpoints.
Write $\Delta_r(T,T')$ for the result when the $r$ shallow data agree.
It is additive along successive pairs.

\subsection{Comparison with profiles}
We need two consequences of path independence. We first explain a
useful comparison for endpoints differing by a replacement on a
bounded local pattern with transported subtrees.

If the replacement site lies in one chunk for type $r$, take up to
$M$ ancestors above it, using the same cut rule. Inside the site one
may pass between the two local
trees by rotations and interchanges, treating the transported
subtrees as letters. This path is inside the chunk. Its lifts
telescope on the enlarged skeleton. More precisely their sum is
the bounded lift for the endpoint pair at the required type on
that skeleton, followed by the common propagation. If the site lies
higher, assume that the full endpoint trees have the same $r$
shallow data. Retain the top pattern and refine the transported
subtrees simultaneously so that the frames on both sides are
fully displayed, and at least $N$ leaves are present. This
requires at most the union of two truncations through depth $a+2$
and a bounded number of further splits. The remaining nontrivial
substitutions are now all in chunks on both sides. Connect the
resulting bounded trees at their fixed shallow data by frame and
forest moves. This path stays valid after substitution. The
placeholders to be expanded are outside the fixed shallow sets at
every step, and each move permits arbitrary subtrees in its slots. The lifts again telescope on this bounded
skeleton. In both cases the comparison agrees with $\Delta_r$ by
path independence. The sizes used here are uniform for any bounded
collection of local patterns. The auxiliary paths can always be
chosen on the truncated skeletons, whose sizes are bounded.

First, if $p_r(T)=p_r(T')$, then
\begin{equation}\label{eq:equalprofile}
 \Delta_r(T,T')\equiv0.
\end{equation}
Indeed, mark each vertex of the two trees by its required lifted type
for the root $r$ at index zero. By Lemma~\ref{lem:exchange} the trees
are connected by local same-profile exchanges on at most six
slots. At the root of each exchange, the required lifted profiles
of the two patterns agree, so they still agree on any refinement,
and at the required type of any shared ancestor. In particular
the full endpoints have equal $r$ shallow data. The preceding
comparison gives $\Delta_r\equiv0$ for this exchange, because
on the bounded display we can choose the zero lift. Adding
along these exchanges proves \eqref{eq:equalprofile}.

Second, for trees with identical $H_{a+1}$,
\begin{equation}\label{eq:splitall}
 T-T'\equiv\sum_{r\in\{S_0,\ldots,S_{a+1}\}}\Delta_r(T,T').
\end{equation}
Choose a path in the fixed-$H_{a+1}$ graph of Section~\ref{sec:frames}. Every step preserves all
sets of shallow data. A step in a $V$ chunk is in a chunk for every
type, so use the same bounded pair from the cut rule in all
computations. Its lifts sum to the raw difference by Rule 2.
Through an outer context their propagated lifts still sum to the raw
difference by Rule 1, since for each output type only its required
intermediate type contributes. A top step in this graph is a
bounded replacement at the full root. Display its $V$ frames on
both sides, refining to at least $N$ leaves. These display the
shallower frames as well. The bounded endpoint comparison applies
to all types on this skeleton, so Rule 2 gives the desired
sum there too. Adding along the path proves
\eqref{eq:splitall}.

\begin{proof}[Proof of Theorem~\ref{th:basis}]
Let $f=\sum_T a_T T$ be a common multilinear identity in degree
$n\ge N_a$. For each type $r$ and each individual $r$ profile the sum
of the coefficients in that profile is zero, by evaluation in a
sufficiently long window. In particular for every list $H=H_{a+1}(T)$
the sum over that list is zero, by the $V$ quotient of
Lemma~\ref{lem:components}. Choose a tree $T_H$ for each occurring
list. Equation~\eqref{eq:splitall} gives
\[
 f\equiv \sum_r\sum_H\sum_{T\text{ with data }H}
                a_T\Delta_r(T,T_H).
\]
For each $r$ we may replace $T_H$ by a single representative for
the coarser $r$ shallow data. By additivity the inner sum changes by
a common difference times the zero sum for $H$. Now group by
the exact profile $p_r(T)$. By \eqref{eq:equalprofile} and
additivity, the difference from the chosen representative is
constant in each such group. Its coefficient sum vanishes. Thus
$f\equiv0$.

We finish by checking the degree bound. The following estimates
count leaves before any substitution. Exposing one extra binary
split or one ancestor with its side slot adds one leaf.
\begin{itemize}
\item A single internal cut has at most $M+3=N+1$ leaves. A frame
has at most $2D$ terminal positions. Thus a single top cut needs
at most $N+2$ leaves and a top diagram at most $N+4$, using the
$q+4$ bound of Lemma~\ref{lem:forest}. An internal diagram with
ancestors needs at most $M+4$. Refinements to the threshold stop at
$N$ whenever needed.
\item For nearby sites start at the corner of the square with the
shorter route in the nested case. Display the two patterns, up to
two paths of at most $5N$ edges, at most $M$ common ancestors and,
if needed, a complete frame. This costs at most
$2(N+2)+10N+M+2D<16N$. A distant square with one short branch uses
less for its upper display. For the other distant cases the two
cuts are handled separately by \eqref{eq:cutsum}.
\item The endpoint comparisons use a local exchange on at most six
slots or a top move on at most $N+2$ slots. For an internal site
add at most $M$ ancestors. For a higher site add at most $a+1$
ancestors and the two frame truncations, each of size at most
$2D$. Both bounds are below $5N$.
\end{itemize}
Thus common displays have size at most $16N$. Uniting one with a
defining cut adds at most $N+2$ leaves, and even two abstract guards
cost at most $2(a+3)$ more. The total is less than $32N$. All uses
of direct comparison on windows are therefore justified. Since the
space of multilinear polynomials in fixed names in each degree is
finite-dimensional, taking bases of the identity spaces through
degree $32N$ proves the theorem.
\end{proof}

\section{The codimension cost of merging products}\label{sec:integral}

For a class $\mathcal V$, write $c_n(\mathcal V)$ for the dimension
of the space of multilinear words in $n$ distinct names modulo its
identities, with products in the given signature. Let $\mathcal T_a$
be defined by the window identities when each of the $a+2$ entries
of \eqref{eq:table} has its own operation, used at all integer indices
and zero on other pairs. Summing the operations gives the original
product. Passing to the sum preserves the rate in this construction.
Indeed $\mathcal T_a$ has the same lower witnesses as in
Section~\ref{sec:growth}. In its length grading a nonzero labelled
word of degree at least two must have all edge types consistent,
since any mismatch gives a monomial identity on the labelled windows.
A full tripling may permute its three inputs by equality of their
labelled evaluations. Thus the path count in Section~\ref{sec:growth}
applies directly, with no mark and $n_0=1$, and gives the same upper
bound. We now quantify what changes in the multilinear quotients.

\begin{proposition}[Factorial lower bound]\label{prop:factorial}
For $n\ge1$ we have $c_n(\mathcal B_a)\ge n!$.
\end{proposition}
\begin{proof}
Start a comb with the two different inputs of $V_iU_i\to W_{i+1}$.
At each doubling add a fresh leaf at the current lifted type.
At a tripling place the current $U$ subtree on the right and add
a fresh $V$ leaf on the left. Each new leaf has greater mass than
every preceding leaf. The $n!$ labellings of the resulting comb give
distinct profiles at this one root, hence linearly independent images.
Degree one is immediate.
\end{proof}

\subsection{An integral description in every degree}

Fix $n\ge2$. Let $\mathcal H_j(n)$ denote the set of lists $H_j(T)$
actually realized by trees on the $n$ names, and put
$h_j(n)=|\mathcal H_j(n)|$. In particular $h_0(n)=1$. Write
$P_j=\mathbb Z[\mathcal H_j(n)]$ for the free abelian group on these
lists and $E_j$ for the free abelian group on exact profiles at $S_j$.
In this section abbreviate $p_{S_j}(T)$ to $p_j(T)$. Define
\[
 \pi_j:E_j\longrightarrow P_j,\qquad p_j(T)\longmapsto H_j(T).
\]
This is well defined even in small degrees. A leaf at depth $i\le j$
has lifted type $S_{j-i,0}$ at output $S_{j,0}$, and deeper leaves
cannot have that type. Write $\tau_j:P_{a+1}\to P_j$ for truncation
of a list to its first $j$ entries, extended linearly.

Let $F_n$ be the free abelian group on the named planar binary trees.
Define the profile map and the comparison of lists by
\begin{align*}
 \Phi:F_n&\longrightarrow\bigoplus_{j=0}^{a+1}E_j,
 &\Phi(T)&=(p_j(T))_{j=0}^{a+1},\\
 \Psi:\bigoplus_{j=0}^{a+1}E_j&\longrightarrow\bigoplus_{j=0}^{a}P_j,
 &\Psi(x)&=\bigl(\pi_j x_j-\tau_j\pi_{a+1}x_{a+1}\bigr)_{j=0}^{a}.
\end{align*}

\begin{theorem}[Integral profile sequence]\label{th:integral}
For every $a\ge1$ and $n\ge2$ the sequence
\begin{equation}\label{eq:exact}
 F_n\xrightarrow{\ \Phi\ }\bigoplus_{j=0}^{a+1}E_j
 \xrightarrow{\ \Psi\ }\bigoplus_{j=0}^{a}P_j\longrightarrow0
\end{equation}
is exact over $\mathbb Z$. It remains exact over every field, and
$\ker\Phi$ spans the kernel after base change. In particular the
codimensions of both classes are independent of the field and
\begin{equation}\label{eq:generalcost}
 c_n(\mathcal T_a)-c_n(\mathcal B_a)=\sum_{j=0}^{a} h_j(n).
\end{equation}
\end{theorem}

\begin{proof}
Certainly $\Psi\Phi=0$. Each $\pi_j$ is surjective, so $\Psi$ is
surjective by taking the last input zero. Put $L=\operatorname{im}\Phi$.
We claim that for $0\le j\le a$ the entire group $\ker\pi_j$,
supported only in the $j$th coordinate, lies in $L$.

Proceed by increasing $j$. The kernel in question is generated by
differences of profiles with the same $H_j$. A difference within
one component of the $S_j$ graph can already be realized in this
coordinate alone by the integral construction of Lemma~\ref{lem:pure}.
For small $n$ a single list $H_j$ can describe several components.
The following extra move connects them.

\emph{A four-branch exchange.}
At a vertex of depth exactly $j$ make the replacement
\begin{equation}\label{eq:four}
 ((AB)(CD))\ \longrightarrow\ ((AC)(BD))
\end{equation}
with arbitrary nonempty subtrees. Consider the difference of the
two full columns. At each $\ell\ge j+2$ the four slots have identical
lifted types, so the difference there is zero. At $\ell=j+1$ the
displayed vertex has type $S_1$ and its two children have type $W$.
The two profiles belong to one component, as witnessed by
\[
 ((AB)(CD))\ \longrightarrow\ ((BA)(CD))\
 \longrightarrow\ ((CA)(BD))\ \longrightarrow\ ((AC)(BD)).
\]
The outer moves are interchanges. The middle move exchanges two
$V$ slots at the same index. Thus Lemma~\ref{lem:pure} allows us
to subtract the $\ell=j+1$ difference alone. For $\ell<j$ the
lists $H_\ell$ are unchanged, so the induction hypothesis removes
each such coordinate separately. This leaves exactly the desired
single-coordinate difference at $j$. This uses the full integer image $L$.
For instance, at $j=0$, $a=1$ and $n=4$, the move changes the
unrooted pairing. By Lemma~\ref{lem:components} its $W$ difference
cannot be obtained from commutators alone. This is why the argument
here does not replace the guard construction in Section~\ref{sec:lifts}.

\emph{Connecting all trees with given $H_j$.}
Align the shallow leaves by permuting positions of the same lifted
type, as in Lemma~\ref{lem:components}. If no nonleaf $W$ slot
remains, the list already determines the profile. Otherwise, in each
nonleaf $W$ slot we may reroot arbitrarily inside its component.
Root its tree on any internal edge. Its four incident branches now
have exactly the form on the left of \eqref{eq:four}. The extra
exchange, together with child interchanges, permits either regrouping
at this edge. The path-shortening argument of
Lemma~\ref{lem:components} connects all labelled trees on the names
of that slot. For two or three leaves rerooting alone suffices up to
order. If there is more than one slot, the transfer and name
exchanges of that lemma first arrange the sizes and name sets.
All these moves are either within one component or instances of
\eqref{eq:four}. Summing their separate lifts proves the claim.

For $x\in\ker\Psi$, subtract a linear combination of actual tree
columns matching $x_{a+1}$. This is possible because every basis
element of $E_{a+1}$ is realized. The remainder has last coordinate
zero, and each remaining coordinate lies in its own $\ker\pi_j$.
By the claim it belongs to $L$, proving exactness.

The cokernel of $\Phi$ is free by \eqref{eq:exact}, and its image
is free as a subgroup of a finite-rank free abelian group. Hence
the two short exact sequences with middle groups $F_n$ and
$\bigoplus_jE_j$ both split over $\mathbb Z$. Tensoring with any
field preserves these sequences, including the kernel of $\Phi$.

Finally, in the labelled signature a nonzero word of degree at least
two has its output type specified by the top operation. Conversely
a tree and an output type determine a unique consistent labelling.
The basis-input test of Lemma~\ref{lem:test} therefore identifies
$c_n(\mathcal T_a)$ with $\sum_j\operatorname{rank}E_j$. The same
test gives $c_n(\mathcal B_a)=\operatorname{rank}\Phi$. Subtraction
proves \eqref{eq:generalcost}.
\end{proof}

\begin{corollary}[One list over all fields]\label{cor:integral}
For each $a\ge1$ a single finite list of integral multilinear
identities of degree at most $32N_a$ is a basis over every field.
\end{corollary}
\begin{proof}
For $2\le n\le32N_a$ take a $\mathbb Z$-basis of $\ker\Phi$ in
degree $n$. Its images span all identities in that degree over
each field by Theorem~\ref{th:integral}. Their union therefore
suffices by Theorem~\ref{th:basis}. This completes the proof of
Theorem~\ref{th:main}.
\end{proof}

\subsection{Counting the lists}

For $j>0$ write $x_i$ for the number of leaves at depth $i$, $r_i$
for the number of nonleaf positions there and $p=\sum_{i=1}^j x_i$.
Starting with $r_0=1$, use nonnegative integers $x_i$ with
$r_i=2r_{i-1}-x_i\ge0$. Then
\begin{equation}\label{eq:count}
 h_j(n)=\sum \frac{n^{\underline p}}{x_1!\cdots x_j!},
 \qquad n^{\underline p}=n(n-1)\cdots(n-p+1),
\end{equation}
where the empty product is one. Keep precisely the tuples satisfying
\[
 (r_j=0\ \text{and}\ p=n)\quad\text{or}\quad
 (r_j>0\ \text{and}\ p+2r_j\le n).
\]
Indeed, the summand counts choices of disjoint name sets. At each
depth the chosen leaves can occupy any available positions. If any
nonleaf slots remain, each needs at least two further leaves and
one can absorb all spare leaves. These conditions are thus sufficient
as well as necessary.

\begin{corollary}[Sharp onset of polynomiality]\label{cor:poly}
For $n\ge D=2^{a+1}$ the difference \eqref{eq:generalcost} is a
polynomial in $n$ of degree $2^a-1$ with leading coefficient
$1/(2^a-1)!$. At $n=D-1$ this polynomial exceeds the actual
difference by exactly one.
\end{corollary}
\begin{proof}
For $j\le a$ and $n\ge D$, only $r_j>0$ is possible and every such
tuple is feasible, since $p+r_j\le 2^j$ gives $p+2r_j\le 2^{j+1}$.
The largest $p$ at level $j$ is $2^j-1$. Equality requires no earlier
leaves and just one final nonleaf slot, since any earlier leaf uses
more than one position at depth $j$. The leading term thus comes
only from $j=a$. At $n=D-1>2^a$ no list with $r_j=0$ is possible.
Among the tuples with $r_j>0$ the only one requiring $D$ leaves
has $j=a$, $p=0$ and $r_a=2^a$. Its contribution is one.
\end{proof}

For the basic table let $\mathcal C_3=\mathcal T_1$. For $n=2$
the depth-one set consists of both names. For $n=3$ it consists of
one of the three names. For $n\ge4$ it can be empty or a singleton.
Adding $h_0(n)=1$ gives
\[
 c_n(\mathcal C_3)-c_n(\mathcal B_1)=
 \begin{cases}
  0 & n=1,\\
  2 & n=2,\\
  4 & n=3,\\
  n+2 & n\ge4 .
 \end{cases}
\]
Degree one is separate because a single leaf carries no operation
label. Both quotients then have dimension one.

For example, at $a=2$ the eventual difference is the cubic
\[
 3+3n+\binom n2+\binom n3+n(n-1).
\]
It takes the values $122$ and $167$ at $n=7$ and $8$. The actual
differences are $121$ and $167$. The missing list at seven leaves
would require all four positions at depth two to be nonleaves.

\pdfbookmark[1]{Funding and AI use declaration}{declarations}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.


\clearpage
\pdfbookmark[1]{References}{bibliography}
\renewcommand{\bibfont}{\small\raggedright}


\begin{thebibliography}{99}

\bibitem{GZ}
A. Giambruno and M. Zaicev, \emph{Minimal varieties of algebras of
exponential growth}, Adv. Math. \textbf{174} (2003), 310--323.
\doi{10.1016/S0001-8708(02)00047-6}.

\bibitem{GMZ}
A. Giambruno, S. Mishchenko and M. Zaicev,
\emph{Codimensions of algebras and growth functions},
Adv. Math. \textbf{217} (2008), 1027--1052.
\doi{10.1016/j.aim.2007.07.008}.

\bibitem{GK20}
A. E. Guterman and D. K. Kudryavtsev,
\emph{Upper bounds for the length of non-associative algebras},
J. Algebra \textbf{544} (2020), 483--497.
\doi{10.1016/j.jalgebra.2019.10.030}.

\bibitem{GK22}
A. Guterman and D. Kudryavtsev,
\emph{Algebras of slowly growing length},
Internat. J. Algebra Comput. \textbf{32} (2022), 1307--1325.
\doi{10.1142/S0218196722500564}.

\bibitem{HJM}
I. R. Hentzel, D. P. Jacobs and S. V. Muddana,
\emph{Experimenting with the identity $(xy)z=y(zx)$},
J. Symbolic Comput. \textbf{16} (1993), 289--293.
\doi{10.1006/jsco.1993.1047}.

\bibitem{JK}
J. Je\v zek and T. Kepka, \emph{Free entropic groupoids},
Comment. Math. Univ. Carolin. \textbf{22} (1981), 223--233.
\href{https://dml.cz/handle/10338.dmlcz/106070}{DML-CZ 106070}.

\bibitem{Kelly}
D. Kelly, \emph{Groupoid identities common to four abelian group
operations}, preprint, 2009.
\href{https://arxiv.org/abs/0906.4401}{arXiv:0906.4401}.

\bibitem{Li1}
Y. Li, \emph{Foundations of Structural Generation: Length Profiles,
Quotient Bounds and Exponential Growth Rates}, preprint, 2026.
\href{https://hexagonmath.org/2612.09237v1}{Hexagon 2612.09237v1}.

\bibitem{Li2}
Y. Li, \emph{Growth Laws and the Existence of Critical Cores in
Algebraic Generation}, preprint, 2026.
\href{https://hexagonmath.org/2612.09241v1}{Hexagon 2612.09241v1}.

\bibitem{Li3}
Y. Li, \emph{Optimal Generator Bounds for Algebraic Generation},
preprint, 2026.
\href{https://hexagonmath.org/2612.09245v1}{Hexagon 2612.09245v1}.

\bibitem{Li4}
Y. Li, \emph{Rigidity and Representations of Critical Cores in
Algebraic Generation}, preprint, 2026.
\href{https://hexagonmath.org/2612.09253v1}{Hexagon 2612.09253v1}.

\bibitem{Mimram}
S. Mimram, \emph{Rewriting techniques for relative coherence},
Log. Methods Comput. Sci. \textbf{21} (2025), no.~3, article~7.
\doi{10.46298/lmcs-21(3:7)2025}.

\end{thebibliography}
\end{document}